\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.32in,textheight=9in,headheight=14pt,headsep=17pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{HTML}{143D59}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Prime factors of odd perfect numbers and the numerator of the abundancy index},
 pdfauthor={Haozun Huang},pdfsubject={Spectral heights, divisor sums and prime divisors of odd perfect numbers},
 pdfkeywords={odd perfect numbers, abc, spectral height, abundancy index, resultants, Lean 4}]{hyperref}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\Z}{\mathbb Z}

\newcommand{\rad}{\operatorname{rad}}

\newcommand{\abc}{\ensuremath{abc}}
\newcommand{\abcj}[1]{\mathcal A_{#1}}
\newcommand{\Kc}{K_{\mathrm{eff}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\string:\,\detokenize{#1}}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newtheorem{theorem}[lemma]{Theorem}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\Mexp}{4\,000\,000}
\newcommand{\eps}{\varepsilon}

\newcommand{\ii}{\mathbf 1}
\newcommand{\ep}[1]{\epsilon_{#1}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Prime factors of odd perfect numbers\\[3pt]
and the numerator of the abundancy index\par}
\vspace{9pt}
{\large Haozun Huang}\quad{\small (contributor)}\par
\vspace{3pt}
{\small\href{https://orcid.org/0009-0001-3656-0400}{ORCID 0009-0001-3656-0400}
\quad$\cdot$\quad Version 2, December 2026}
\end{center}

\begin{abstract}
For an odd integer \(N>1\), write \(\sigma(N)/N=A/D\) in lowest
terms and let \(q\) be its largest prime factor. We prove by elementary
interpolation that \(q^3\ge N\) forces
\(\log A\gg\sqrt{\log N\log\log N}\).
A separate argument using an absolute spectral height inequality gives
\(q^{3+\epsilon}<150A^{2+\epsilon}N\), where
\(\epsilon=1/(\Mexp h)\) and \(h\) counts the primes dividing
\(N\) exactly once, with a minimum of one. If \(q\nmid D\), the
factor \(A^{2+\epsilon}\) can be replaced by \(A^2\).
In particular, every odd perfect number satisfies
\(q^{3+1/\Mexp}<600N\) without a rational \abc\ estimate.
With the rational \abc\ inequality at increment \(1/69\) and
multiplier \(\kappa\), we obtain the stronger bound
\(p^{10}\le 6^3(1000\kappa)^{1000}N^3\) for every prime divisor
\(p\) of every odd perfect number.
\end{abstract}

\section{Prime factors and reduced numerators}\label{intro}

Acquaah and Konyagin \cite{AK} proved that the largest prime factor
\(q\) of an odd perfect number \(N\) satisfies \(q^3<3N\).
We ask what can force a saving in the exponent \(1/3\).
Allowing the abundancy index to vary leads to a second question.
If \(q^3\ge N\), how large must the reduced numerator of \(\sigma(N)/N\) be?

Write \(\sigma(n)=\sum_{d\mid n}d\), \(P^+(n)=\max\{p\text{ prime}:p\mid n\}\)
for \(n>1\), and \(v_p(n)\) for the exponent of \(p\) in \(n\).
Throughout, \(N>1\) is odd, \(q=P^+(N)\), and
\[
 \frac{\sigma(N)}{N}=\frac AD,\qquad
 A=\frac{\sigma(N)}{\gcd(N,\sigma(N))},\qquad
 D=\frac{N}{\gcd(N,\sigma(N))}.
\]
All logarithms are natural. We say that \(r^a\Vert N\) \emph{supplies}
\(q\) if \(q\mid\sigma(r^a)\). If \(q\Vert N\) and \(q\nmid AD\),
exactly one prime power supplies \(q\). All three arguments track how the other divisor sums supply powers of \(r\).

\begin{theorem}[Spectral bound]\label{thm:general}
Let \(N>1\) be odd and \(q=P^+(N)\). Put
\[
 h=\max(1,\#\{p\text{ prime}:p\Vert N\}),\qquad
 H=\Mexp h,\qquad \ep h=1/H.
\]
Then
\begin{align}
 q^{3+\ep h}&<150A^2N &&\text{if }q\nmid D,\label{eq:B1}\\
 q^{3+\ep h}&<150A^{2+\ep h}N &&\text{in all cases}.\label{eq:B2}
\end{align}
For any prescribed reduced ratio \(A/D\), put
\(h_*=\max(1,v_2(A))\) and \(\ep*=1/(\Mexp h_*)\).
Every odd \(N>1\) of that ratio satisfies
\begin{equation}\label{eq:B3}
 q<(150A^{2+\ep*})^{1/(3+\ep*)}\,N^{1/(3+\ep*)}.
\end{equation}
For variable ratios one has
\begin{equation}\label{eq:B4}
 q\ge N^{1/3}\quad\Longrightarrow\quad
 \log\frac{\sigma(N)}{\gcd(N,\sigma(N))}>
 \sqrt{\frac{\log 2}{120\,000\,000}\log N}.
\end{equation}
\end{theorem}

The restriction \(q\nmid D\) in \eqref{eq:B1} is necessary.
For \(N=q\) prime, \(A=q+1\) and \(D=q\), so the unrestricted
inequality would force \(q^{1/\Mexp}<150(1+1/q)^2\) for arbitrarily
large \(q\). The constant in \eqref{eq:B3} is uniform in \(D\)
and covers, in particular, odd multiply perfect numbers of fixed multiplicity.

\begin{corollary}[Odd perfect numbers]\label{thm:600}
If \(N\) is odd and \(\sigma(N)=2N\), then
\[
 P^+(N)^{3+1/\Mexp}<600N,\qquad
 P^+(N)<(600N)^{1/3-1/36\,000\,003}.
\]
\end{corollary}

Corollary~\ref{thm:600} improves on \(q^3<3N\) precisely when
\(N>200^{12\,000\,000}/3\). The large crossover reflects the
coefficient \(600\). The result leaves the existence of odd perfect
numbers open.

\begin{theorem}[Variable numerators]\label{thm:extra}
There is an absolute \(c>0\) such that every odd \(N>1\)
with \(q=P^+(N)\) sufficiently large and \(q\nmid D\) satisfies
\begin{equation}\label{eq:subpower}
 q^3\exp\!\big(c\sqrt{\log q\log\log q}\big)<150 A^2 N .
\end{equation}
Consequently, for every odd \(N>1\),
\begin{equation}\label{eq:extra}
 q^3\ge N\quad\Longrightarrow\quad
 \log A\gg\sqrt{\log N\log\log N}.
\end{equation}
\end{theorem}

Equation~\eqref{eq:extra} improves the asymptotic order of
\eqref{eq:B4}. The proof in Section~\ref{sec:interpolate} is elementary,
with no numerical threshold asserted. In the odd perfect case the
fixed power of Corollary~\ref{thm:600} and the subpower estimate
of Yates \cite[Theorem 1.1]{Yates} both give stronger savings than
\eqref{eq:subpower}.

\begin{theorem}[Bounded suppliers]\label{thm:supply}
With the notation of Theorem~\ref{thm:general}, let \(s_0\ge1\)
be an integer. Suppose that every prime power \(r^a\Vert N\)
with \(q\mid\sigma(r^a)\) satisfies \(a\le s_0\).
Set \(L=s_0(s_0+1)\). Then
\begin{align}
 q>A &\ \Longrightarrow\quad
 q^{3L+1}<3A[3A(s_0+2)N]^L,\label{eq:boundedP}\\
 q^3\ge N &\ \Longrightarrow\quad
 N<[3A(s_0+2)]^{3(L+1)}.\label{eq:boundedN}
\end{align}
When \(s_0=2\), one has the stronger assertions
\begin{equation}\label{eq:specialP}
 q\le3A^2\ \text{ or }\ q^{13}<(100AN)^4,\qquad
 q^3\ge N\ \Longrightarrow\quad A>N^{1/12}/100 .
\end{equation}
\end{theorem}

The last bound applies in particular to every cube-free odd integer
with \(P^+(N)\ge N^{1/3}\). Only the exponents supplying \(q\)
are restricted. For squarefree \(N\) already \(q\mid D\), since no
\(t+1\) for \(t\mid N\) prime is divisible by \(q\). See also
Standrik \cite{Standrik}. Section~\ref{sec:bounded} gives an elementary proof.

\begin{theorem}[A specified share of the prime powers]\label{thm:mass}
For the same \(N,q,A,D\), define
\[
 W(N)=\prod_{\substack{p^b\Vert N\\ b=2\ \text{or}\ b\ge3\ \text{odd}}}p^b .
\]
Let \(d\ge1\) be an integer with \(W(N)^d\ge N\).
Put \(L=5000d^2\). Then
\begin{equation}\label{eq:massP}
 q^{3+1/L}<150d A^{1+1/L}N\quad(q\nmid D),\qquad
 q^{3+1/L}<150d A^2 N\quad\text{always}.
\end{equation}
In particular
\begin{equation}\label{eq:massN}
 q^3\ge N\quad\Longrightarrow\quad
 A>\frac{N^{1/(3L+3)}}{(150d)^{L/(L+1)}} .
\end{equation}
\end{theorem}

This elementary result permits arbitrarily many primes of multiplicity
one and places no upper bound on the exponent of a supplier.
For odd perfect \(N\) with \(q\Vert N\), a qualitative fixed saving
of this shape follows already from the radical bound in
\cite[Theorem 1.2, equation (2)]{Yates}, since
\(W(N)\le\rad(N/q)^2\). We keep an explicit coefficient and allow
the reduced ratio to vary.

\paragraph{A separate use of rational \abc.}
Write \(\rad(n)=\prod_{p\mid n}p\), the product over distinct primes.
For integers \(j,\kappa\ge1\) let \(\abcj j(\kappa)\) denote the assertion
\begin{equation}\label{hyp}
 z^j\le\kappa^j\rad(xyz)^{j+1}
 \qquad(x,y\in\Z_{>0},\ x+y=z,\ \gcd(x,y)=1).
\end{equation}
The effective estimate of \mbox{OpenAI} \cite{OAI,OAICode}
supplies \(\abcj j(\Kc(j))\), where
\begin{equation}\label{tower}
 w=2^{64000(j+2)},\qquad d=2^{w^{50}},\qquad l=2^{d^3},
 \qquad \Kc(j)=3^l .
\end{equation}
Indeed its parameter \(\delta/(1+2\delta)\) equals \(1/(j+2)\)
for \(\delta=1/j\). Raise the estimate with exponent \(1+1/j\)
to the power \(j\). We state the transfer separately so that
the exact external input and its numerical cost are visible.

\begin{theorem}[All prime divisors of an odd perfect number]\label{thm:10}
Assume \(\abcj{69}(\kappa)\). For every odd perfect number \(N\)
and every prime \(p\mid N\),
\begin{equation}\label{eq:10}
 p^{10}\le C_{10}(\kappa)N^3,\qquad
 C_{10}(\kappa)=6^3(1000\kappa)^{1000}.
\end{equation}
In particular \eqref{eq:10} holds with the multiplier \(\Kc(69)\)
of \eqref{tower}, using the effective rational \abc\ theorem.
\end{theorem}

The saving in the exponent of \(N\) relative to \(1/3\) is \(1/30\).
The upper bound in \eqref{eq:10} beats \((3N)^{1/3}\) for
\(N>C_{10}(\kappa)^3/3^{10}\). With \eqref{tower} this is a
much higher threshold than the one in Corollary~\ref{thm:600}.
Yates \cite[Theorem 1.5]{Yates} obtains \(3/10\) without rational
\abc\ when the supplier has exponent at least four and a single row
supplies its remaining valuation. Theorem~\ref{thm:10} removes those
restrictions at the cost of the rational multiplier.

\paragraph{Comparison and proof strategy.}
Taylor \cite{TaylorFactors} treats later prime factors and their products.
Xin \cite{Xin} obtains a fifth-power bound for a prime of multiplicity
two. Here the critical case is \(q\Vert N\).
For an odd perfect number, \(N/q\) is then a square.
Yates \cite[Theorems 1.1--1.5]{Yates} gives a subpower saving in
general and fixed powers under additional supply conditions.
We use his two congruence precisions and his comparison of near
multiples of exponents in Sections~\ref{sec:precisions} and~\ref{sec:layers}.

For varying \(A/D\), the cofactor \(N/q\) need not be a square.
Primes occurring just once can account for much of its logarithm.
In Section~\ref{sec:interpolate} we use a common divisibility condition
to interpolate at those primes. Sections~\ref{sec:bounded} and~\ref{sec:mass}
give elementary power bounds under the two structural hypotheses above.
Afif \cite{Afif} studies a common even exponent away from a distinguished
prime. Pollack \cite{Pollack,PollackGCD} considers finiteness with
boundedly many prime factors and distribution questions.
Our estimates apply to individual integers.

The spectral argument of Section~\ref{sec:spectral} applies
\cite[Corollary 3.5]{SpectralPaper} to an imaginary quadratic point.
Appendix~\ref{sec:direct} derives the same comparison from
\cite{SpectralLean} by checking strict stability.
Neither argument uses \eqref{hyp}.

For the rational \abc\ argument, Sussman
\cite[Theorems 3.3--3.4]{Sussman} obtains \(5/16\) at increment
\(1/1000\). His transfer for \(UmP=D(P+1)\sigma(m)\), with
\(m\) an odd square and \(U<P\), also yields
\(q^{16}\le K_{\rm tr}(NA^2)^5\) when \(q\Vert N\), \(A<q\)
and \(N/q\) is a square. Section~\ref{sec:sharp} explains which
steps we use and how a second integral gap and a resultant give
\(3/10\). Proposition~\ref{prop:tail} gives a fixed-ratio consequence
without a square cofactor.

\paragraph{Relation to the first version.}
At the same increment \(1/69\), Theorem~\ref{thm:10} improves
the exponent \(9/28\) in \cite[Theorems A and B]{V1}. That version
also gave \(8/25+\eps\) by varying the increment.
The companion \emph{Earlier bounds and auxiliary results} retains
the proofs and original labels A--D, including the two supply models
and the height bound for binary quintics. Appendix~\ref{formal}
records the scope of the Lean checks for this revision.

\section{Reduction of the abundancy equation}\label{sec:reduce}

For \(i\ge0\) let \(S_i(t)=1+t+\cdots+t^i\), and set \(S_{-1}=0\).
For \(t\ge3\) we use
\begin{equation}\label{eq:geom}
 t^i\le S_i(t)<\tfrac32t^i,\qquad (t-1)S_i(t)=t^{i+1}-1 .
\end{equation}

The reduction isolates the prime power supplying \(q\) and removes
both its prime \(r\) and \(q\) from \(N\). The remaining cofactor \(B\)
must then satisfy two divisibility conditions. The proposition below
bounds the part of \(r^a\) that survives cancellation against \(q+1\).
We first deduce Theorem~\ref{thm:general} from it, then prove it in
Sections~\ref{sec:reduce}--\ref{sec:spectral}.

\begin{prop}[Reduced system]\label{prop:reduce}
Let \(A,D,h,K,\gamma,V\) be positive integers with \(D<A\)
and \(2^h\le A\). Suppose \(r\) is an odd prime and \(B\) is an odd
positive integer prime to \(r\), with at most \(h-1\) prime factors
of multiplicity one. Put \(F=K+1\). If
\begin{equation}\label{eq:reduced}
 G=S_K(r)+\gamma,\qquad 2\mid G,\qquad r\nmid G,\qquad
 GV=AB,\qquad D\sigma(B)=r^KV ,
\end{equation}
then \(r^F\le (50A\gamma V)^{\Mexp h}\).
\end{prop}

In particular, for an odd square \(B\) coprime to \(r\), the equations
\(\sigma(B)=r^K V\), \(V\mid B\), \(S_K(r)+\gamma=2B/V\)
imply \(r^F\le(100\gamma V)^{\Mexp}\).
Indeed, take \(A=2,D=h=1\). The right side \(2B/V\) is even
and prime to \(r\). This application needs only the displayed system,
irrespective of whether it comes from an odd perfect number.

\begin{proof}[Proof of Theorem~\ref{thm:general} assuming Proposition~\ref{prop:reduce}]
We have \(D\mid N\), \(D<A\) and \(A\ge2\).
Each \(p\Vert N\) contributes at least one factor of 2 to
\(\sigma(N)\), and \(v_2(\sigma(N))=v_2(A)\) since \(N,D\) are odd.
Thus \(h\le h_*\) and \(2^h\le A\), including \(h=1\) when there
are no such primes. If \(q\mid D\), then \(q\le D<A\) and \(q\le N\),
which give \eqref{eq:B2}. Suppose \(q\nmid D\).
For \(q^e\Vert N\), \(e\ge2\), both \(q^e\) and \(S_e(q)\)
divide \(AN\). They are coprime, so \(q^4<AN\).
If \(q\Vert N\) and \(q\mid A\), we have \(q^2(q+1)\mid AN\),
whence \(q^4<A^2N\). In both cases \eqref{eq:B1} follows.

It remains to consider \(q\Vert N,\ q\nmid AD\).
Then \(v_q(\sigma(N))=1\) and \(q\nmid q+1\), so exactly one
prime power \(r^a\Vert N\) supplies \(q\) in its divisor sum.
Write
\begin{equation}\label{eq:split}
 N=qr^aB,\qquad S_a(r)=qm,\qquad q+1=r^j s,\qquad r\nmid s.
\end{equation}
Here \(r\nmid mB\), \(s\) is even, and \(a\ge2\) since \(r+1<q\).
As \(q+1\le S_a(r)+1<r^{a+1}\), we have \(j\le a\).
Set \(K=a-j\). The identity \(S_a=S_{j-1}+r^jS_K\) gives a
positive integer
\begin{equation}\label{eq:gamma}
 \gamma=ms-S_K(r)=\frac{S_{j-1}(r)+m}{r^j},
 \qquad m\le\gamma r^j<2m .
\end{equation}
For the strict inequality use \(S_{j-1}(r)<r^j/2\) and \(\gamma\ge1\).
These formulas include \(j=0\).
Consequently \(q<3r^K\), so \(q>r\ge3\) forces \(K\ge1\).

Cancelling in \(D\sigma(N)=AN\) gives \(Dms\sigma(B)=Ar^KB\).
The common value
\[
 V=\frac{AB}{ms}=\frac{D\sigma(B)}{r^K}
\]
is integral, as its reduced denominator divides two coprime integers.
Thus \(G=ms\) satisfies \eqref{eq:reduced}. There are at most
\(h-1\) primes of multiplicity one in \(B\), since \(q\) has already
been removed. There is no need to assume \(V\mid B\).
By \eqref{eq:gamma} and \eqref{eq:geom},
\begin{equation}\label{eq:scaleN}
 \frac Bq=\frac{mV}{Ar^j}(1+1/q)>\frac{\gamma V}{2A},\qquad
 \frac N{q^3}=\frac Bq\frac{mr^a}{S_a(r)}>\frac{m\gamma V}{3A}.
\end{equation}
Now \(q<r^{K+1}\le(50A\gamma V)^H\).
Multiply \(q^{1/H}<50A\gamma V\) by \(q^3<3AN/(\gamma V)\)
to obtain \eqref{eq:B1}. This also proves \eqref{eq:B2}.

For \eqref{eq:B3}, if \(q>A\) use \(\ep*\le\ep h\) in
\((q/A)^{\ep h}q^3<150A^2N\). For \(q\le A\) use
\(q^3\le A^2N\). Finally let \(N\le q^3\) and \(L=\log A\).
Equation~\eqref{eq:B2} gives
\[
 \log N<3H\big(\log150+(2+1/H)L\big)
 <30HL\le120\,000\,000 L^2/\log2 .
\]
Here \(150^2<2^{15}\) and \(L\ge h\log2\).
All quantities are positive, proving \eqref{eq:B4}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:600}]
We have \(A=2,D=1\), so \(h=1\) by the preceding parity count.
Apply \eqref{eq:B1} and use
\(1/3-\Mexp/12\,000\,001=1/36\,000\,003\).
\end{proof}

\subsection*{The exponents after removing two primes}
For the proof of Proposition~\ref{prop:reduce} set
\begin{equation}\label{eq:constants}
 \begin{gathered}
 S=50A\gamma V,\quad H=\Mexp h,\quad X=r^F,\quad
 C=(r-1)\gamma-1,\quad M=X+C=(r-1)G,\\
 Y=\log X,\qquad R=\log r,\qquad g=\log S .
 \end{gathered}
\end{equation}
Then \(S\ge100\), \(C\) is positive and odd, \(4\mid M\),
\(r\nmid C M\), and \(\gcd(C,M)=1\). We argue by contradiction,
assuming throughout the proof
\begin{equation}\label{eq:bad}
 X>S^H.
\end{equation}
Each \(t^b\Vert B\), \(t\) prime, gives a row with data
\[
 S_b(t)=r^k u,\quad r\nmid u,\quad e_t=v_t(V),\quad m_t=v_t(M).
\]
A sum or product over rows includes \(k=0\), with empty products equal
to one. Comparing the \(r\)-part of \eqref{eq:reduced} and the part
prime to \(r\) gives
\begin{equation}\label{eq:budget}
 \sum k=K+v_r(A)-v_r(D),\quad
 V=r^{v_r(A)}\frac{D}{r^{v_r(D)}}\prod u,\quad
 m_t=b-e_t+v_t(A)+v_t(r-1).
\end{equation}
Indeed \(v_r(V)=v_r(A)\). In particular \(\prod u\le V\),
\(\prod t^{e_t}\le V\), \(b\le m_t+e_t\), and
\(r^K\le D r^{\sum k}\). Also \(kR\le KR+\log A<Y(1+1/H)\),
so \(2k\le3F\) under \eqref{eq:bad}. Individual \(k\)'s can exceed \(F\)
in the reduced equations without the size assumption.

\section{Two precisions and the short range}\label{sec:precisions}

The two reductions here are adapted from Yates
\cite[Lemma 2.3, Lemma 3.1 and Corollary 3.2, equations (14)--(18)]{Yates}.
We apply them to the shifted polynomial \(S_K+\gamma\) after removing
the full \(r\)-part of \(q+1\). The following integer counting argument
takes the place of a complex resultant estimate.

\begin{lemma}\label{lem:box}
Let \(K,\gamma,k,n\ge1\) be integers and \(z\ne0\) an integer.
If \(n\) divides both \(S_K(r)+\gamma\) and \(1-zr^k\), then
\[
 n\le |z|^K(F+\gamma)^k,\qquad F=K+1.
\]
\end{lemma}
\begin{proof}
Put \(P(T)=1+T+\cdots+T^K+\gamma T^K\), \(Q=|z|\),
\(L=F+\gamma\), and \(d=zr^{k-1}\). Modulo \(n\) we have
\(rd=1\), \(d^k=z\), and \(P(d)=0\). For \(0\le x<n\) consider the
sequence \(a_i\equiv xd^i/n\bmod1\), represented in \([0,1)\).
These \(n\) sequences are distinct at \(i=0\), and satisfy
\(a_{i+k}\equiv z a_i\), \(P(T)a\equiv0\bmod1\), with \(T\) the
forward shift.

For \(0\le s<k\), divide the \(s\)-th coordinate into
\(LQ^{e_s}\) equal half-open intervals, where
\(e_s=\lfloor(K+k-1-s)/k\rfloor\).
Writing \(K=ak+b\), \(0\le b<k\), shows that \(\sum_s e_s=K\).
Two sequences in the same box give actual differences \(y_s\)
of the first \(k\) representatives. Extend by \(y_{i+k}=zy_i\)
over the reals. These values agree modulo one with the differences
at all indices. For \(0\le i<k\), \(0\le j\le K\), write
\(i+j=s+lk\) with \(0\le s<k\). Then \(l\le e_s\), hence
\(|y_{i+j}|<1/L\). Thus \((P(T)y)_i\) is an integer of absolute
value less than one. The shift relation makes \(P(T)y=0\) everywhere.

Taking first differences gives
\((1+\gamma)y_{i+F}=y_i+\gamma y_{i+K}\).
All values are bounded by the largest initial absolute value.
If \(Q>1\), a nonzero term contradicts boundedness.
If \(Q=1\), the sequence has period \(2k\). A maximum attained
sufficiently far along forces both predecessors in this weighted
average to equal the maximum. One is the immediate predecessor,
so repetition proves constancy on a period. As \(P(1)>0\) the
constant is zero. The box therefore determines \(x\), and there
are \(L^kQ^K\) boxes.
\end{proof}

For \(k>0\) and \(e_t<b\) we have \(t^{b-e_t}\mid G\).
First take \(n=t,z=u\), using \(S_b(t)\equiv1\bmod t\).
Next take \(n=t^{b-e_t},z=u(1-t)\), since
\((1-t)S_b(t)=1-t^{b+1}\). This gives the bounds
\begin{equation}\label{eq:precisions}
 t\le t^{e_t}u^K(F+\gamma)^k,\qquad
 t^b\le t^{e_t}(tu)^K(F+\gamma)^k .
\end{equation}
In the first bound \(t^{e_t}\) can be omitted whenever \(t\mid G\).
For \(e_t\ge b\) both displayed bounds are immediate, and for
\(k=0\) use \(u=S_b(t)>t^b\).

Suppose \(F\le4500h\). If \(r\mid A\), then
\(X\le A^F\le S^H\), contradicting \eqref{eq:bad}.
Thus \(\sum k\le K\) even when \(r\mid D\).
Since \(4h\le4^h\le A^2\), we have \(F+\gamma\le(50A\gamma)^2\).
Put \(T_0=V(\prod u)^K(F+\gamma)^{\sum k}\). We get
\begin{equation}\label{eq:short}
 \rad(B)\le T_0\le S^{2K},\qquad
 B\le T_0\rad(B)^K\le S^{2K^2+2K}.
\end{equation}
Here \(V^{K+1}\le V^{2K}\).
For each row \(r^k\le 2^k t^b\), including \(k=0\). Consequently
\[
 r^K\le D\,2^{\sum k}B\le S^{2K^2+3K},\qquad
 X\le S^{(2K+3)F}.
\]
If \(F\le700\), then \((2K+3)F\le1401\cdot700<H\), a contradiction.
Henceforth \(F>700\). It follows from \eqref{eq:bad} that
\begin{equation}\label{eq:smallC}
 Y>350,\qquad 8\log C\le8(R+\log\gamma)<Y,\qquad M<2X.
\end{equation}

\section{Rows of multiplicity one, two and three}\label{sec:layers}

Set \(B_i=\prod_{t^i\Vert B}t^i\).
The signs in the congruences below come from \(r^F\equiv-C\bmod M\).
Our use of near multiples of \(F\) and \(k\) follows the approach
of Yates \cite[equations (19)--(21) and Proposition 3.4]{Yates}.
We need only a constant or a linear term in the expansion modulo \(t^b\).

\begin{lemma}\label{lem:layers}
Under \eqref{eq:reduced} and \eqref{eq:bad},
\begin{align}
 B_1^{1000}&\le S^{3\,003\,000h}X,\label{eq:linear}\\
 B_2^{2000}&\le(r^{36}S^{96})^{2000}X^{15},\label{eq:square}\\
 B_3&\le S^3.\label{eq:cubic}
\end{align}
\end{lemma}
\begin{proof}
For \(b=3\),
\(S_3(t)=(t+1)(t^2+1)\). The two factors have gcd 2.
Since \(r\) is odd, \(u\ge t+1\), giving \eqref{eq:cubic}.

\paragraph{Multiplicity one.}
For \(k>0,\ e_t=0\), we have \(t\mid G\), \(t\mid M\) and
\(1+t=r^ku\), where \(u\) is even. We claim
\begin{equation}\label{eq:linear-row}
 r^{k^2}\le(3\gamma)^{3k}u^{3F}.
\end{equation}
For \(k=1\), multiplying \(G\) by \(u^K\) modulo \(t\) yields
\(t\mid S_K(u)+\gamma u^K\), a positive integer at most
\((2+\gamma)u^K\). As \(t\ge r\), this suffices.
For \(k\ge2\) put
\[
 l=\left\lfloor\frac{2F-1+k}{2k}\right\rfloor,\qquad
 a=(F-kl)_+,\qquad d=(kl-F)_+ ,
\]
where \(x_+=\max(x,0)\). Then
\(F+d=kl+a\), \(kl\le F+k\), and
\(\max(a,d+1)\le\lfloor2k/3\rfloor\).
Indeed \(1-k\le2(F-kl)\le k+1\), and
\(\lfloor(k+1)/2\rfloor\le\lfloor2k/3\rfloor\) for \(k\ge2\).
This choice allows \(l=0\) and \(k>F\).
Now
\[
 t\mid r^a+C r^d u^l,\qquad
 r^k u=t+1\le3\gamma r^{\lfloor2k/3\rfloor}u^l .
\]
The expression divisible by \(t\) is positive.
Raising the inequality to \(3k\) and using \(k(l-1)\le F\)
proves \eqref{eq:linear-row}.

If \(1000hk\le F\), then \(r^{1000hk}\le X\).
Otherwise \eqref{eq:linear-row} gives \(r^k\le S^3u^{3000h}\)
when \(e_t=0\). For \(e_t>0\) simply use \(t\le t^{e_t}\).
Thus in every row with \(b=1\),
\[
 t^{1000h}\le
 \big(t^{e_t} S^3u^{3000h+1}\big)^{1000h} X .
\]
There are at most \(h-1\) such rows, so the product of the
parenthesized quantities is at most
\(S^{1+3(h-1)+3000h+1}\le S^{3003h}\).
Multiply and take the \(h\)-th root to obtain \eqref{eq:linear}.

\paragraph{Multiplicity two, local bound.}
For \(k>0,\ e_t=0\), we have \(t^2\mid M\).
Choose \(i\in\{1,2\}\), \(l\ge1\) with \(kl\le3F\) and
\(|iF-kl|\le k/3\).
When \(k>F\) use \(i=l=1\), as \(2k\le3F\).
Otherwise write \(F=jk+s\), \(0\le s<k\).
For \(s\le k/3\) take \((1,j)\), for \(s\ge2k/3\) take \((1,j+1)\),
and in between take \((2,2j+1)\).
Put \(a=(iF-kl)_+\), \(d=(kl-iF)_+\). Modulo \(t^2\) we have
\(r^{kl}u^l\equiv1+lt\), so
\begin{equation}\label{eq:J}
 t^2\mid J=r^a(1+lt)-(-C)^i r^d u^l .
\end{equation}
If \(J\ne0\), bound \(t^2\) by \(|J|\).
If \(J=0\), the first term alone exceeds \(t\) and equals the second.
In either case
\[
 t\le r^{\lfloor k/3\rfloor}(l+2)C^2 u^l
 \le r^{k/3}C^2S^l ,
\]
since \(l+2\le3^l\) and \(3u\le S\).
Using \(r^k\le2t^2\) and \(2C^4\le(rS)^4\), then cubing
and cancelling, gives \(r^k\le(rS)^{12}S^{6l}\).
For \(l\le1500\), \eqref{eq:bad} gives \(S^{12000l}<X^5\).
For \(l>1500\), \(kl\le3F\) gives \(2000k<4F\).
Since \(t^2<r^ku\), in both cases
\begin{equation}\label{eq:peak}
 (t^2)^{2000}\le\big((rS)^{12}S\big)^{2000}X^5 .
\end{equation}

\paragraph{Multiplicity two, spacing and summation.}
We first record a spacing property used again in Section~\ref{sec:sharp}.
If \(t<t'\), \(r^k\mid S_2(t)\) and \(r^{k'}\mid S_2(t')\), then
\begin{equation}\label{eq:spacing}
 r^{\min(k,k')}\le t+t'+1 .
\end{equation}
The left side divides \((t'-t)(t+t'+1)\).
If \(r\) divides both factors, then \(r\mid2t+1\), so
\(r\mid4S_2(t)-(2t+1)^2=3\). In this case \(t\equiv1\bmod3\)
and \(S_2(t)\equiv3\bmod9\). Thus the minimum exponent is at most one
and the conclusion still follows.

Keep only rows with \(k>0,\ e_t=0,\ t>27u\).
The product of \(t^2\) over the discarded rows is at most \(S^{54}\).
Indeed \(t\le27\) contributes at most \(27^{54}<100^{40}\).
For \(t>27\), a row with \(e_t>0\) costs at most \(t^{2e_t}\),
a row with \(k=0\) costs at most \(u\), and \(t\le27u\) then implies
\(u\ge2\) and \(t^2\le u^{12}\). Apply \eqref{eq:budget}.

For two retained rows with \(t<t'\), we have
\(r^{k'}>t'^2/u'>3t'\).
Hence \eqref{eq:spacing} gives \(r^k\le3t'\).
It follows that \(t^2<3t'u\), and cubing and using \(t>27\)
gives \(t^5\le t'^3u^3\). Multiplying over consecutive rows shows
that the product of retained \(t^2\) is at most
\(t_{\max}^6(\prod u)^3\) if any remain.
Equation~\eqref{eq:peak} now gives \eqref{eq:square}, since
\(54+3+3(12+1)=96\). An empty retained product also satisfies the bound.
\end{proof}

\subsection*{The mass used for stability}
For each rational prime \(p\) put \(m_p=v_p(M)\).
Use only primes in \(B\) for the two products
\begin{equation}\label{eq:HL}
 \HH=\prod_{\substack{t\mid B\\m_t\ge4}}t^{m_t},
 \qquad
 \LL=\prod_{\substack{t\mid B\\2\le m_t\le3}}t^{m_t}.
\end{equation}
Here and below a product indexed by \(t\mid B\) in a row formula
runs over primes. The exponents in \eqref{eq:HL} are taken in \(M\).
Since \(b\le m_t+e_t\), we have
\[
 b\le m_t\ii_{m_t\ge2}+2e_t+\ii_{b=1}.
\]
The last term matters when \(m_t=b=1,\ e_t=0\).
For example \(N=819=3^2\cdot7\cdot13\) has \(A/D=16/9\),
\(B=7,V=8,M=28\). Hence \(B\le V^2 B_1\HH\LL\).
Since \(XV\le rAB\), we deduce
\begin{equation}\label{eq:reserve}
 X\le r S B_1\HH\LL,\qquad
 X^{996}<(\HH\LL)^{1000}.
\end{equation}
For the second inequality take the thousandth power of the first,
use \eqref{eq:linear}, \(r^{1000}\le X^2\) and
\(S^{1000+3\,003\,000h}<X\). This deduction uses no spectral estimate.

\section{The spectral estimate and the three ranges}\label{sec:spectral}

Lemma~\ref{lem:layers} controls the contributions of multiplicities
one, two and three. For the remaining prime powers we need a lower
bound on their combined contribution to a height. The two weights
below differ by \(0.211\), the cost of a square in the final estimate.
All terminating decimals denote exact rationals.

\begin{prop}[Quadratic point]\label{prop:comparison}
With \eqref{eq:constants}--\eqref{eq:bad}, \(F>700\), and
the products \eqref{eq:HL}, we have
\begin{equation}\label{eq:comparison}
 .364 Y+.641\log\HH+.430\log\LL
 \le Y+\log50+\tfrac12\log C.
\end{equation}
\end{prop}

\subsection*{The free choice of weights}
We give the needed specialization of
\cite[Corollary 3.5, pp.~19--20]{SpectralPaper}.
Let \(E/\Q\) be finite Galois and
\(P=[x]\in\mathbb P^1(E)\setminus\mathbb P^1(\Q)\), with \(x\) a row.
At infinity choose a positive definite real metric of determinant one,
extended to complex rows as a Hermitian norm. At a finite place
\(v\mid p\) put \(n_v=[E_v:\Q_p]/[E:\Q]\) and
\(\nu_v=-\log|\cdot|_v\), with \(\nu_v(p)=\log p\).
In particular \(\sum_{v\mid p}n_v=1\).
Use the height
\[
 h(P)=\frac1{[E:\Q]}\sum_{\sigma:E\hookrightarrow\mathbb C}\log\|\sigma x\|
       -\sum_{v\ {\rm finite}} n_v\min_i\nu_v(x_i).
\]
For each finite \(v\), take a unimodular integral row basis
\(\alpha_v,\beta_v\), and write \(P=[\alpha_v+t_v\beta_v]\).
Choose \(c_v\ge0,\ d_v\le c_v\), vanishing outside a finite set, with
\(\nu_v(t_v)\ge c_v,\ \nu_v(\partial t_v)\ge d_v\).
The first coefficient \(\partial\) is recalled below.
For \(S_v\ge\max(h([\alpha_v]),-\log2)\) and any trial weights
\(w_v\ge0\) of finite support put
\begin{equation}\label{eq:integral}
 \psi(c,d,w)=\int_1^2\min(w,d/u,2c/u-w)\,\frac{du}{u}.
\end{equation}
The cited corollary maximizes separately over \(w_v\) and therefore gives
\begin{equation}\label{eq:free}
 \sum_v n_v\,2\big(\psi(c_v,d_v,w_v)-w_vS_v\big)\le2h(P).
\end{equation}
The interval has reciprocal width \(1/2\), accounting for the factor two.
In the notation of \cite[(3.11)]{SpectralPaper}, the prime-power sum is
empty at \(T=2\), and the admissible positive sign gives
\(K_+(2)=\log(128/27)-\gamma_{\rm E}-\log(2\pi)<0\),
where \(\gamma_{\rm E}\) is Euler's constant.
We have dropped this negative term. Nonrationality of the point is
essential for the independent choice of the weights in this formulation.

\subsection*{The first coefficient}
For clarity we recall the convention of \cite[\S\S1--2]{SpectralPaper}.
In Fontaine's \(A_{\rm inf}\) let \(\theta\) denote evaluation and
\(\xi=p-\langle p\rangle\) a generator of its kernel.
For an integral algebraic local number \(t\), let \(\langle t\rangle\)
denote a multiplicative lift from compatible roots, and \(\widetilde t\)
the algebraic lift modulo \(\xi^2\) after inverting \(p\). Then
\[
 \partial t=\theta\big((\widetilde t-\langle t\rangle)/\xi\big).
\]
Changing the compatible roots changes this coefficient by an element
of \(t\mathcal O_{\mathbb C_p}\), harmless at our thresholds.
Compatible choices obey the product rule. For integral \(x,y\) the
additive error is integral, since the difference of brackets lies in
\(\xi A_{\rm inf}\). An unramified integral element has integral
first coefficient by the unramified lift. For \(t=p^m u\), \(m\ge1\)
integral and \(u\) an unramified unit, it follows from \(\partial p=1\)
that \(\nu_v(\partial t)\ge(m-1)\log p\).

Suppose \(p\) is odd, \(y^2\in\Q_p\) and \(\nu_v(y)=a>0\).
Then \(2y\partial y=\partial(y^2)\) for compatible brackets,
so \(\nu_v(\partial y)\ge a-\log p\). The coefficient of \(1+y\)
and that of its inverse have valuation at least
\(\min(0,a-\log p)\), by additivity up to integral error and the
product rule for units. Hence
\begin{equation}\label{eq:ram}
 \nu_v\big(\partial(\pm2y/(1+y))\big)\ge a-\log p .
\end{equation}

\subsection*{The point and its local coordinates}
Take \(\eta^2=-X/C\), \(z=(1+\eta)/2\), \(E=\Q(\eta)\) and
\(P=[z:\eta]\). This is an imaginary quadratic field and
\(z/\eta=(1+1/\eta)/2\) is nonreal.
Use the determinant-one metric
\[
 \|(x,y)\|^2=\frac2{\sqrt3}\big(|x|^2-\Re(\overline x y)+|y|^2\big).
\]
The rows \((1,0),(0,1),(1,1)\) have height
\(S_0=\tfrac14\log(4/3)\). At every place use
\(S_v=h([\alpha_v])\). The relation
\(z(1-z)=M/(4C)\) shows that \(z\) is integral at 2 and
\(2z-1=\eta\) is a unit there. The polynomial is separable modulo 2,
so the local extension at 2 is unramified or split.
Away from \(C\), both coordinates are integral and at least one is a unit.
Above \(p\mid C\) both have valuation \(-v_p(C)\log p/2\).
The norm squared at infinity is \((1+3X/C)/(2\sqrt3)\).
Consequently
\begin{equation}\label{eq:height}
 2h(P)=\log\frac{C+3X}{2\sqrt3}\le\log M .
\end{equation}

Write \(\lambda=\log p\). In the next table a prime is called active
if it divides \(\HH\LL\).
All displayed bases have determinant \(+1\).
\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Place & \(\alpha_v,\beta_v\) & \(t_v\) & \(c_v,d_v\)\\
\midrule
\(p=r\) & \((1,0),(0,1)\) & \(2\eta/(1+\eta)\) & \(Y/2,Y/2-R\)\\
Active, \(\eta\equiv1\) & \((1,1),(0,1)\)&
 \((\eta-1)/(\eta+1)\)& \(m_p\lambda,(m_p-1)\lambda\)\\
Active, \(\eta\equiv-1\)& \((0,1),(-1,0)\)&
 \(-z/\eta\)& \(m_p\lambda,(m_p-1)\lambda\)\\
\(p\mid C\) & \((1,2),(0,1)\)& \(-2/(1+\eta)\)& \(0,-\lambda/2\)\\
Other, including 2 & \((0,1),(-1,0)\)& \(-z/\eta\)& \(0,0\)\\
\bottomrule
\end{tabular}
\end{center}

For \(p=r\) use \eqref{eq:ram} with \(y=\eta\).
For \(p\mid C\) use \(y=1/\eta\) with \(a\ge\lambda/2\).
At an active prime \(p\), \(\eta^2\equiv1\bmod p\)
has two simple roots. They lift to two places of weight \(1/2\) each.
Since \((\eta-1)(\eta+1)=-M/C\), one factor is a unit and the
other has valuation \(m_p\lambda\).
The unramified bound on the latter, after division by a unit,
gives the stated bound on the first coefficient.
At all remaining places \(\eta\) is an unramified unit, and
\(z\) is unramified and integral, including at 2.
All local denominators are nonzero.

\subsection*{Three rational trial weights}
At positive weight put \(c=c_v,\ d=d_v,\ w=w_v\).
We use the following table. Its last column is a lower bound for
\(2(\psi(c,d,w)-wS_0)/c\).
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
Prime & \(w/c\) & lower bound for \(d/c\) & \(a\)&\(b\)& gain\\
\midrule
\(r\) & .682 & .997 & \(997/682\) & \(1003/682\) & .728\\
\(p\mid\HH\) & .66025 & .750 & \(3000/2641\) & \(5000/2641\)& .641\\
\(p\mid\LL\) & .465 & .500 & \(100/93\) & \(2\) & .430\\
\bottomrule
\end{tabular}
\end{center}
In the first row \(d/c=1-2/F\ge1-2/701>.997\).
In every row \(wa\le d\), \(w(a+b)\le2c\), with equality
in the second relation for \(b<2\).
On \([1,a),[a,b),[b,2)\) respectively, the integrand in
\eqref{eq:integral} before the measure is at least
\(w,wa/u,2c/u-w\). These comparisons reduce to linear inequalities
after multiplication by \(u\). Integration gives
\[
 \psi(c,d,w)\ge w\log(ab/2)+w-wa/b+2c/b-c .
\]
Direct integer multiplication gives \((ab/2)^4>4/3\) in each row.
The logarithmic term pays \(wS_0\), leaving after doubling
\(4w-2c\) for \(b<2\) and \(2w-wa\) for \(b=2\), as tabulated.

\begin{proof}[Proof of Proposition~\ref{prop:comparison}]
At every other place put \(w=0\).
For \(p\mid C\) we must still include \(2\psi=d=-\lambda/2\),
whose total negative contribution is at least \(-\tfrac12\log C\).
The remaining places contribute zero.
Apply \eqref{eq:free} and \eqref{eq:height}, remembering that the
two places above an active prime have total weight one.
This gives \eqref{eq:comparison} with \(\log M\)
in place of \(Y+\log50\). Now use \eqref{eq:smallC}.
\end{proof}

\subsection*{Finishing the reduced system}
\begin{proof}[Proof of Proposition~\ref{prop:reduce}]
We already ruled out \(F\le700\) under \eqref{eq:bad}.
Write \(Q=B_1^{641}B_2^{211}B_3^{641}\).
Row by row,
\begin{equation}\label{eq:charge}
 B^{641}\le V^{2564}\,Q\,\HH^{641}\LL^{430}.
\end{equation}
Indeed, if \(m_t\ge4\), use \(b\le m_t+e_t\).
If \(m_t\le3\) and \(e_t>0\), then \(b\le e_t+3\le4e_t\).
Otherwise \(b\le m_t\le3\). The rows \(b=1,3\) are covered by \(Q\),
and \(b=2\) uses \(211+430=641\).
This includes primes dividing both \(C\) and \(B\), where \(m_t=0\).

Exponentiate \(1000\) times \eqref{eq:comparison}, weakening its
right side by adding \(1000R\) after multiplication. We get
\[
 X^{364}\HH^{641}\LL^{430}\le(50 Xr)^{1000}C^{500}.
\]
Use \(XV\le rAB\), \eqref{eq:charge}, \(C\le r\gamma\) and
\(50^{1000}A^{641}\gamma^{500}V^{1923}\le S^{4000}\)
to obtain
\begin{equation}\label{eq:last}
 X^5\le r^{2141}S^{4000}Q .
\end{equation}

If \(700<F\le4500h\), we have
\(B_1^{641}B_2^{211}\le\rad(B)^{641}\), as the supports are disjoint
and \(2\cdot211\le641\).
Equations~\eqref{eq:short} and \eqref{eq:cubic} give
\(Q\le S^{1282K+1923}\).
The \(700\)-th power of the right side of \eqref{eq:last} is
strictly less than \(X^{2141+1359}=X^{3500}\), since
\(700(4000+1282K+1923)\le1359H\).
This contradicts \eqref{eq:last}.

Finally let \(F>4500h\). Raise the right side of \eqref{eq:last}
to the power \(2000\) and apply Lemma~\ref{lem:layers}.
The result is at most
\[
 r^{19\,474\,000}S^{52\,358\,000+3\,849\,846\,000h}X^{4447}
 <X^{4328+976+4447}=X^{9751}.
\]
Here \(19\,474\,000\le4328\cdot4500h\) and
\(52\,358\,000+3\,849\,846\,000h\le976H\).
Since \(9751<10\,000\), this again contradicts \eqref{eq:last}.
\end{proof}

\section{A power lower bound from bounded suppliers}\label{sec:bounded}

Here we use neither a spectral estimate nor \eqref{hyp}. We adapt
Yates' bounded-supplier argument \cite[Theorem 1.4]{Yates} to
the variable numerator \(A\). Specifically, the first modulus in
\eqref{eq:precisions} must be charged only to rows where it divides
\(G\). We first prove the general estimate and then make two
second-order calculations for a square supplier.

\begin{proof}[Proof of Theorem~\ref{thm:supply}, general case]
Assume \(q>A\). If \(q^2\mid N\), then \(q^4<AN\), which suffices.
Otherwise \(q\Vert N,\ q\nmid AD\). Use \eqref{eq:split}--\eqref{eq:scaleN}
and \eqref{eq:budget}, without the size assumption \eqref{eq:bad}.
In particular \(1\le K\le a\le s_0\).
We claim
\begin{equation}\label{eq:boundedR}
 r^K\le A[(s_0+2)\gamma V]^L .
\end{equation}
If \(r\mid A\), then \(r\mid V\), and this is immediate.
If \(r\nmid A\), then \(\sum k\le K\).
Write \(d=F+\gamma\le(s_0+2)\gamma\).
For each row \(t^b\Vert B\) we have
\[
 t^b\le t^{e_t}u^{K(K+1)}(d^k)^{K+1}.
\]
Indeed the case \(b\le e_t\) is immediate. When \(b>e_t\),
we have \(t\mid G\), so we may insert the first precision
\(t\le u^Kd^k\) into \(t^b\le t^{e_t}(tu)^K d^k\).
Both estimates include \(k=0\). Multiplying gives
\[
 B\le V(Vd)^{K(K+1)},\qquad r^K V\le AB\le AV(Vd)^{K(K+1)}.
\]
Cancellation proves \eqref{eq:boundedR}.
Now combine \(q<3r^K\) with \(q^3\gamma V<3AN\) to get
\eqref{eq:boundedP}. If \(N\le q^3\), that estimate gives
\(q<3A[3A(s_0+2)]^L\). This last inequality also holds for
\(q\le A\). Cubing proves \eqref{eq:boundedN}.
\end{proof}

\begin{proof}[Proof of the square-supplier improvement]
Suppose \(s_0=2,\ q>3A^2\). If \(q^2\mid N\), then \(q^4<AN\)
suffices again. In the remaining case the supplier has exponent two.
Put \(Z=m\gamma V\). It suffices to show
\[
 q\le 3\cdot400^2 Z^4.
\]
Indeed \(q^3Z<3AN\) and \(3^5\cdot400^2<100^4\).
We have \(q<3r^K\) and thus \(r>A>D\). If \(j>0\),
then \(K=1\), \(r<2m\) and \(q<6m\). Hence take \(K=2\),
\(j=0,\ \gamma=m,\ Z=m^2 V\).

As \(r\nmid AD\), we have \(\sum k=2\).
There is a row with \(k\in\{1,2\}\) and \(u^2\le V^k\).
For a single returning row use \(u\le V\), and for two take the
smaller \(u\). Fix that row. Since \(t\nmid u\), both \(u\mid V\)
and \(t^{e_t}\mid V\) give \(t^{e_t}u\le V\).
Use the second inequality of \eqref{eq:precisions} and \(r^ku<2t^b\)
to obtain
\begin{equation}\label{eq:pickrow}
 r^k\le2(3+m)^k Vt^2 .
\end{equation}

Suppose, to get a contradiction, that \(r>400 Z^2\).
For \(b=1,\ e_t>0\) we have \(t\le V\), while for \(b=1,\ e_t=0\)
we have \(t\le u^2(3+m)^k\le16m^2V^2\).
Either contradicts \(r<2t\).
If \(b=2,\ e_t>0\), use \(r<2t^2\le2V^2\).
Thus \(b\ge2\), and either \(e_t\ge2\), so \(t^2\le V\),
or \(b-e_t\ge2\), so \(t^2\mid G=r^2+r+1+m\).

In the latter case \(r^ku\equiv1+t\bmod t^2\).
For \(k=1\), multiplying \(G\) by \(u^2\) gives
\begin{equation}\label{eq:lift1}
 t^2\mid 1+u+(1+m)u^2+(2+u)t.
\end{equation}
For \(k=2\), square \(ru\equiv-1-(1+m)u-t\bmod t^2\)
and use \(r^2u^2\equiv u(1+t)\). This gives
\begin{equation}\label{eq:lift2}
 t^2\mid 1+(1+2m)u+(1+m)^2u^2+(2+(1+2m)u)t .
\end{equation}
Both expressions are positive. Their constant and linear coefficients
are bounded respectively by \(4mu^2,3mu\) and \(9m^2u^2,5mu\).
Consequently \(t\le7mu\) in the first case and \(t\le14mu\) in the
second, by considering \(t\le mu\) and \(t>mu\).

For \(k=1\) we now have \(t^2\le49Z\), including the case
\(t^2\le V\). Thus \eqref{eq:pickrow} gives \(r\le392 Z^2\).
For \(k=2\) we have \(t^2\le196Z^2\), whence
\(r^2\le32\cdot196 Z^3\). Both are contradictions.
This proves the desired upper bound for \(q\).
Finally if \(N\le q^3\) and \(q>3A^2\), cancel \(q^{12}\)
to get \(q<(100A)^4\). For \(q\le3A^2\) this is immediate.
Hence \(N<(100A)^{12}\).
\end{proof}

\section{A lower bound from the sizes of the prime powers}\label{sec:mass}

The hypothesis on \(W(N)\) makes a prescribed portion of
\(\log N\) accessible to estimates for squares and odd powers.
This permits unbounded supplier exponents.

\begin{proof}[Proof of Theorem~\ref{thm:mass}]
Write \(L=5000d^2\). If \(q^2\mid N\), then \(q^4<AN\), which
suffices. Otherwise \(N=qt\), \(q\nmid t\) and \(W(N)=W(t)\le t\).
Thus \(d\ge2\) and \(q\le t^d\le t^L\).
If \(q\mid D\), then
\(q^{3+1/L}\le q^3t=q^2 N<A^2 N\).
If \(q\mid A\), the divisibility \(q^2(q+1)\mid AN\) gives
\(q^3<AN\), and \(q\le A\).
Both conclusions of \eqref{eq:massP} follow in the latter case.

Suppose \(q\Vert N,\ q\nmid AD\). Use Section~\ref{sec:reduce}
and put \(Z=50d\,m\gamma V\ge100\). By \eqref{eq:scaleN}
it suffices to show \(q\le A Z^L\), since then
\[
 q^{1/L}\le A^{1/L}50d\,m\gamma V,\qquad q^3m\gamma V<3AN.
\]
For \(F\le50d\) the proof of \eqref{eq:boundedR} gives
\(r^K\le A[(K+2)\gamma V]^{K(K+1)}\).
That proof only uses \(K\le s_0\) at this step, so we may take \(s_0=K\).
Since \((K+2)\gamma V\le2Z\le Z^2\), we obtain
\[
 q<3r^K\le A Z^{2+2K(K+1)}\le A Z^L.
\]
Now let \(F>50d\). We show \(X\le Z^L\), which suffices as \(q<X\).
Suppose instead \(X>Z^L\).

Next consider any \(S_{2i+1}(t)=r^ku\) with \(i\ge1\).
The identity
\[
 S_{2i+1}(t)=S_i(t)(t^{i+1}+1)
\]
has two factors exceeding \(t^i\) whose gcd divides 2.
All of \(r^k\) therefore divides one factor, so \(t^{2i+1}\le u^3\).
The same argument with \(q\) in place of \(r\) applies to
\(S_a(r)=qm\) if \(a\) is odd. Since \(a\ge K>2\), it follows that
\begin{equation}\label{eq:mass-cost}
 W(N)\le m^3 V^3 B_2 .
\end{equation}

We adapt the quadratic estimate in Lemma~\ref{lem:layers}. For the
rounding argument we still have \(2k\le3F\), since
\(v_r(A)=v_r(V)\), \(r^{\sum k}\le r^K V\) and \(V^2<X\).
The estimates for the square layer used only that the scale was at
least \(100\), \(3V\) and \(2\gamma\), in addition to the indicated
power cutoff. Each of these lower bounds holds for \(Z\).
For each retained row take \(l\ge1\) as in \eqref{eq:J}, so
\(kl\le3F\) and \(r^k\le(rZ)^{12}Z^{6l}\).
For \(l\le50d\) we have \(6l\cdot80d\le24000d^2\le5L\).
For \(l>50d\) we have \(80dk\le5F\). Both cases give
\[
 (t^2)^{80d}\le \big((rZ)^{12}Z\big)^{80d}X^5 .
\]
The discarded product still costs at most \(Z^{54}\) and the same
spacing argument bounds the retained product by \(t_{\max}^6 Z^3\)
if nonempty. Consequently
\[
 B_2^{80d}\le(r^{36}Z^{96})^{80d}X^{15}.
\]
With \eqref{eq:mass-cost} this gives
\[
 W(N)^{80d}\le(r^{36}Z^{102})^{80d}X^{15}<X^{58+2+15}.
\]
Here \(2880d<58F\) and \(8160d\le2L\). Now
\(X=r^{K+1}\le qr^a\le N\), contradicting \(N\le W(N)^d\).

Finally, if \(N\le q^3\) and \(q\nmid D\), the first inequality in
\eqref{eq:massP} gives \(q<A(150d A)^L\).
For \(q\mid D\) use \(q<A\) instead. Cubing proves \eqref{eq:massN}.
\end{proof}

One way to read this result is to put \(\eta=\log W(N)/\log N\).
For \(\eta>0\) we may take \(d=\lceil1/\eta\rceil\le2/\eta\), obtaining
\[
 q^3\ge N\quad\Longrightarrow\quad
 A>\frac{\eta}{300}\,
 \exp\!\left(\frac{\log^2 W(N)}{60\,003\log N}\right).
\]
This estimate is useful even for some \(\eta\) tending to zero.
When \(W(N)=1\) the hypotheses give no information.

\section{A logarithmic gain for variable numerators}\label{sec:interpolate}

The obstacle to applying the counting argument of Yates
\cite[Sections 3--6]{Yates} to general odd integers is the
presence of many primes of multiplicity one. At multiplicity two or
higher, distinct rows of the same prime length are subject to a spacing
restriction. At multiplicity one the corresponding order is just two,
and many primes of the form \(u r^k-1\) could have the same small \(u\).
We use the additional condition that they all divide \(r^F+C\).

We will prove the following estimate for the full reduced system
\eqref{eq:reduced}, without a spectral or rational \abc\ input. Write
\(\lambda=\log S\), so \(\lambda\ge\log100\). Then
\begin{equation}\label{eq:loggain}
 Y\ll\frac{\lambda^2}{\log\lambda}.
\end{equation}
All implied constants in this section are absolute.

\subsection{Rows other than simple prime factors}

We give details of the changes needed in Yates' argument, in particular
where the cofactor \(B\) need not be a square and \(D\) need not be one.
For each \(t^b\Vert B\) use the row notation in Section~\ref{sec:reduce}.
Write \(w=kR\), \(U=\log u\), \(T=\log t\), \(e=e_t\).
Then
\begin{equation}\label{eq:moment}
 \sum U\le\lambda,\quad \sum eT\le\lambda,\quad
 \sum w=(F-1)R+O(\lambda),\quad
 w+U-\log(3/2)<bT\le w+U.
\end{equation}
Rows with \(k=0\) have zero weight \(w\).
All odd \(b\ge3\) together contribute \(O(\lambda)\) to \(\sum w\)
by the factorization used in \eqref{eq:mass-cost}. For \(b=1\)
the rows with \(e>0\) also contribute \(O(\lambda)\), and the remaining
rows satisfy
\begin{equation}\label{eq:single-k}
 k^2 R\le 3k\lambda+3F U
\end{equation}
by \eqref{eq:linear-row}. This single-row estimate can be used
without \eqref{eq:bad}.

\begin{lemma}\label{lem:even}
We have \(R\ll\lambda\), and
\[
 \sum_{b\ {\rm even}} w
 \ll\frac{\lambda^2}{\log\lambda}
       +\lambda\sqrt{\frac{Y}{\log\lambda}} .
\]
In particular \(Y\ll\lambda^2\).
\end{lemma}
\begin{proof}
We may assume \(Y>2\lambda\). Thus \(2k\le3F\) by \eqref{eq:budget}.
For even \(b\) and \(k>0\) the analogue of
\cite[Proposition 3.4]{Yates} is
\begin{equation}\label{eq:even-k}
 k^2 R\ll k(R+\lambda)+F(1+U).
\end{equation}
Indeed, among the five fractional parts of \(iF/k\), \(0\le i\le4\),
two are in the same quarter of the unit interval. Thus there exist
\(1\le i\le4\), \(1\le l\le5F/k\) with
\(\Delta=iF-lk\) satisfying \(|\Delta|\le k/4\).
The lower bound on \(l\) uses \(k\le3F/2\).
By \eqref{eq:precisions} or directly from \(t^{(b-e)_+}\mid G\),
\[
 r^{\Delta_+}\equiv (-C)^i r^{(-\Delta)_+}u^l(1-t)^l
 \pmod {t^{(b-e)_+}}.
\]
For \(l>b/2\) use the two Pad\'e pairs in \cite[Lemma 3.3]{Yates}
with \(n'=b/2\). Each gives polynomials \(P,Q\) satisfying
\(P(t)\equiv(1-t)^l Q(t)\bmod t^b\), of size at most
\(t^{b/2}\exp(O(l))\) at \(t\). Their determinant is a nonzero
multiple of \(t^b\), so for at least one pair
\[
 r^{\Delta_+}Q(t)-(-C)^i r^{(-\Delta)_+}u^lP(t)\ne0 .
\]
If \(l\le b/2\), use \(P(t)=(1-t)^l,Q(t)=1\), when the difference
is odd. In both cases we obtain
\[
 bT-\lambda\le(b-e)_+T\le
 kR/4+4(R+\lambda)+lU+bT/2+O(l).
\]
This includes \(e\ge b\). Now \eqref{eq:moment} gives \eqref{eq:even-k}.

We use the following consequences of \cite[Lemmas 4.1--4.4]{Yates}
only for even \(b\) with \(k>0\). Those lemmas use distinct odd primes
\(r,t\) and \(S_b(t)=r^k u\), \(r\nmid u\).
For \(u=1\), the length \(b+1\) is a prime divisor of \(r-1\).
At a fixed length the successive \(k\)'s more than double.
For \(t>10u\), the length is again a prime divisor of \(r-1\)
and the pair \((b+1,k)\) determines the row.
For \(t>10u^2\), at a fixed length the successive \(k\)'s grow
by a factor exceeding \(3/2\).

We now prove \(R\ll\lambda\), following
\cite[Proposition 5.1]{Yates}. Otherwise, take a sequence with
\(R/\lambda\to\infty\). Then \(r>A>D\), hence \(\sum k=F-1\).
We have \(F\to\infty\) by \eqref{eq:boundedR} with \(s_0=K\).
Rows of odd multiplicity have total \(k=o(F)\). Indeed the rows
of total weight \(O(\lambda)\) contribute \(o(1)\), and in
\eqref{eq:single-k} we can absorb the first term, leaving total
\(k\le 6F\lambda/R\).
For even rows \eqref{eq:even-k} gives
\[
 k\ll 1+\sqrt{F(1+U)/R}.
\]
There are \(O(\lambda)\) rows with \(u>1\). By Cauchy--Schwarz
their \(k\)'s sum to \(O(\lambda(1+\sqrt{F/R}))\).
For \(u=1\) use the geometric growth at each of the at most
\(\omega(r-1)\) lengths. Since \(\omega(r-1)=o(R)\), where
\(\omega\) counts distinct prime factors, we obtain
\[
 F\le o(F)+o(R)+o(\sqrt{FR}),\qquad F=o(R).
\]
The estimate for \(\omega\) follows by bounding the product of \(j\)
distinct primes below by \(j!\).

Choose a sufficiently large absolute \(k_0\). For \(k>k_0\)
we can absorb \(k(R+\lambda)\) in \eqref{eq:even-k}, giving
\(k^2R\ll F(1+U)\). Thus \(u=1\) is impossible since \(F=o(R)\).
The sum of these \(k\)'s is \(O(F\lambda/R)=o(F)\).
For \(1\le k\le k_0\), the second estimate in \eqref{eq:precisions}
gives \(kR\ll F(T+U+1)\), since \(k_0(\lambda+\log F)=o(R)\).
If \(t\le10u\), then again \(u=1\) is impossible and the sum is
\(O(F\lambda/R)\). For \(t>10u\) we have \(U<T\) and \(bT\ll FT\).
These rows are determined by a bounded \(k\) and a prime length
\(O(F)\), hence there are \(O(F/\log F)=o(F)\) of them by
Chebyshev's bound. This contradicts \(\sum k=F-1\).

With \(R\ll\lambda\) established, use the selection in
\cite[Lemma 6.1]{Yates}. If there are \(j\) even rows with \(t\le10u^2\),
then \(j!\le10^j\exp(2\lambda)\), so \(j\ll\lambda/\log\lambda\).
For the remaining even rows keep a largest \(k\) at each length.
There are at most \(\omega(r-1)\ll\lambda/\log\lambda\) such
representatives, accounting for at least one third of the corresponding
sum of \(w\)'s. Now \eqref{eq:even-k} gives
\(w\ll\lambda+\sqrt{Y(1+U)}\). Cauchy--Schwarz on the selected rows
gives the asserted estimate for even multiplicities.
There are at most \(h\ll\lambda\) simple factors. Applying
\eqref{eq:single-k} to them costs \(O(\lambda^2+\lambda\sqrt Y)\)
in total. Combining the estimates with \eqref{eq:moment} gives
\(Y\ll\lambda^2+\lambda\sqrt Y\), as required.
\end{proof}

\subsection{An interpolation argument for simple prime factors}

Suppose \eqref{eq:loggain} fails. By Lemma~\ref{lem:even} we may take
a sequence for which \(\lambda\to\infty\),
\[
 Y\log\lambda/\lambda^2\to\infty,\qquad Y\ll\lambda^2.
\]
The total weight of the even rows is now \(o(Y)\). In view of
\eqref{eq:moment}, simple rows with \(k>0,\ e=0\) have total
weight \((1+o(1))Y\). Each gives a distinct prime
\(t=ur^k-1\) dividing \(r^F+C\).

Discard the rows with \(U\ge(\log\lambda)/100\). There are at most
\(100\lambda/\log\lambda\) of them, so \eqref{eq:single-k} and
Cauchy--Schwarz give total weight \(o(Y)\).
Rows of weight below \(\lambda/(\log\lambda)^2\) also cost \(o(Y)\).
The remaining rows satisfy
\begin{equation}\label{eq:selection}
 u\le\lambda^{1/100},\qquad
 \frac{\lambda}{(\log\lambda)^2}\le kR\ll\lambda\sqrt{\log\lambda}.
\end{equation}
If \(R\ge\lambda^{1/20}\), counting the possible pairs \((u,k)\)
already gives \(O(\lambda^{1+1/100-1/20}\sqrt{\log\lambda})\) rows,
of total weight \(o(Y)\). Thus we may take \(R<\lambda^{1/20}\).

For small \(R\), counting pairs loses too much. We instead fix \(u\)
and group nearby exponents \(k\). The divisibilities \(ur^k-1\mid r^F+C\)
force an interpolation identity on any sufficiently crowded interval.
Comparing \(r\)-adic valuations then bounds the number of interpolation
nodes that one coefficient can account for.

\begin{lemma}\label{lem:interp}
Let \(H_0=\lfloor\lambda^{1/10}\rfloor\) and
\(n=\lceil(\log\lambda)^8\rceil\). For all sufficiently large indices
of the sequence and fixed \(u\), fewer than \(2n\) of the remaining
\(k\)'s belong to any interval of length \(H_0\).
\end{lemma}
\begin{proof}
Assume otherwise. At each such \(k_i\) write
\(F=l_i k_i+a_i\) with \(|a_i|\le k_i/2\). Choose \(n\)
indices with all \(a_i\) nonnegative or all nonpositive. Put
\[
 k=\min_i k_i,\qquad d_i=k_i-k,\qquad
 x=ur^k,\quad z_i=r^{-d_i},\quad
 l=\max_i l_i,\quad b=\max(0,-\min_i a_i).
\]
The two integers
\[
 y_i=r^{a_i+b}u^{l-l_i},\qquad c=-C r^b u^l
\]
satisfy \(x\equiv z_i,\ c\equiv y_i\bmod t_i\).
Indeed \(t_i=u r^{k_i}-1\), \(r^F\equiv-C\bmod t_i\), and
both \(r,u\) are units modulo \(t_i\). The common sign implies
\(0\le a_i+b\le(k+H_0)/2\). Also,
\[
 l-l_i\le1+\frac{F H_0}{k^2},\qquad
 \frac{F H_0}{k^2}=\frac{Y R H_0}{(kR)^2}
       \ll R H_0(\log\lambda)^4.
\]
Thus \(\log\max_i y_i\le(1/2+o(1))kR\), and
\begin{equation}\label{eq:target-c}
 \log |c|\le R+\lambda+bR+(1+F/k)\log u
       \ll kR(\log\lambda)^5 .
\end{equation}

Let \(P\) have degree below \(n\) and interpolate \(P(z_i)=y_i\).
Set
\[
 D_0=\prod_i\prod_{j\ne i}|r^{d_j}-r^{d_i}|,\qquad Q=D_0P.
\]
The Lagrange basis polynomials are
\(\prod_{j\ne i}r^{d_i}(r^{d_j}T-1)/(r^{d_j}-r^{d_i})\).
Consequently \(Q\in\Z[T]\), and with \(\|\cdot\|_1\) the sum
of absolute coefficient values,
\[
 \log D_0\ll n^2 H_0 R=o(kR),\qquad
 \log\|Q\|_1\le\log\max_i y_i+O(n^2 H_0 R)\le(1/2+o(1))kR .
\]
All the distinct \(t_i\) divide \(Q(x)-D_0c\).
Since \(n\log u=o(kR)\),
\[
 |Q(x)|\le\exp((n-1/2+o(1))kR),\qquad
 |D_0 c|\le\exp(O((\log\lambda)^5 kR)).
\]
The sum of these bounds is less than \(\prod t_i\ge r^{kn}\),
so \(Q(x)=D_0c\). Writing \(s=\deg Q\), integrality gives
\(|Q(x)|\ge x^s-\|Q\|_1 x^{s-1}\ge x^s/2\).
Hence \(s\ll(\log\lambda)^5\).

Now write \(Q(T)=\sum_j q_j T^j\), omitting zero coefficients.
At most \(s\) of the distinct \(d_i\) give a tie in the minimum of
\(v_r(q_j)-jd_i\) over \(j\), since the slopes on the lower
envelope decrease strictly at a tie. At every other \(d_i\) the
unique minimizing term gives
\[
 v_r(q_j)-jd_i=v_r(Q(z_i))=v_r(D_0)+a_i+b
\]
using \(r\nmid u\). It follows that
\[
 (k+d_i)(l_i-j)=F-v_r(q_j)+v_r(D_0)+b-jk .
\]
For fixed \(j\) the right side is independent of \(i\).
The left side is positive and at most \(2F\), because
\(l_i\ge F/(k+H_0)-1\gg\lambda/(\log\lambda)^{3/2}\)
and \(j\le s\). If three points shared this \(j\), their three
distinct \(k_i\)'s would have least common multiple at most \(2F\).
Each pair has gcd at most \(H_0\), whence their least common multiple
is at least
\[
 \frac{k^3}{H_0^3}\ge\frac{\lambda^{3-3/20-3/10}}{(\log\lambda)^6}>2F
\]
for large \(\lambda\), since \(F\ll\lambda^2\).
Thus \(n\le s+2(s+1)\), contradicting the bound on \(s\).
\end{proof}

Partitioning the range in \eqref{eq:selection} into such intervals
and summing over \(u\) gives at most
\(O(\lambda^{1/100}n(1+\lambda\sqrt{\log\lambda}/H_0))\)
remaining rows. Their total weight is \(o(Y)\).
This contradicts \eqref{eq:moment}, proving \eqref{eq:loggain}.

\begin{proof}[Proof of Theorem~\ref{thm:extra}]
In the cases \(q^2\mid N\) and \(q\Vert N,\ q\mid A\),
Section~\ref{sec:reduce} gives \(q^4<A^2N\).
This implies \eqref{eq:subpower} since
\(\sqrt{\log q\log\log q}=o(\log q)\).
For \(q\Vert N,\ q\nmid AD\), \eqref{eq:scaleN} gives
\[
 \lambda<\log(150 A^2N/q^3),\qquad
 \log q<Y\ll\lambda^2/\log\lambda .
\]
In particular \(\log\lambda\gg\log\log q\) for large \(q\).
This proves \eqref{eq:subpower} with some absolute \(c>0\).
If \(q^3\ge N\), use \(\log q\ge(\log N)/3\) and cancel \(N\).
For the omitted case \(q\mid D\), simply use \(A>q\).
\end{proof}

\section{The exponent \texorpdfstring{\(3/10\)}{3/10} with a rational multiplier}\label{sec:sharp}

We prove Theorem~\ref{thm:10} under \(\abcj{69}(\kappa)\).
We use the elementary reduction, Lemma~\ref{lem:box} and
the spacing property \eqref{eq:spacing}. The radical grouping,
the first integral gap and the division into supplier cases follow
Sussman \cite[Proposition 3.7, Lemma 3.10 and Propositions 3.11--3.12]{Sussman}.
The main extra steps are to compare two distinct return weights
for a sextic supplier, to reverse a congruence for a quartic supplier,
and to eliminate a pair of rows of equal weight.

Take \(q=P^+(N)\). If \(q^2\mid N\), then \(q^4<2N\) suffices.
When \(q\Vert N\), the factor \(q+1\) exhausts the 2-part of
\(\sigma(N)=2N\). Thus \(N/q\) is a square by parity of \(S_i(t)\)
for odd \(t\). Specialize \eqref{eq:split}--\eqref{eq:scaleN} to
\(A=2,D=1\). We have even \(a\ge2\), \(B\) an odd square, and
\[
 G=S_K(r)+\gamma=ms,\qquad GV=2B,\qquad \sigma(B)=r^KV .
\]
Put \(Z=m\gamma V\) and \(L=1000\). Keeping the factor \(m\)
in \eqref{eq:scaleN} gives the first of the inequalities
\begin{equation}\label{eq:qZ}
 q^3Z<6N,\qquad q\le (L\kappa)^{1000} Z^3.
\end{equation}
Cubing the first inequality and multiplying by the second gives
\(q^{10}<6^3(L\kappa)^{1000}N^3\). The task is thus to bound
\(q\) in terms of \(Z^3\). The exponent three fixes the target in
each of the following cases.

\subsection{Large supplier exponents}
Write \(R_B=\rad(B)\), \(\rho=\rad(XCM)\), using the definitions
in \eqref{eq:constants}. We have \(X+C=M\) with coprime positive
summands. As \(G\mid2B\) and \(R_B^2\le B\),
\begin{equation}\label{eq:radical}
 \rho\le2r(r-1)CR_B,\qquad
 \rho^2\le2r^2(r-1)C^2VM\le2r^5\gamma^2VM .
\end{equation}
Square \eqref{hyp} at increment \(1/69\) and cancel \(M^{70}\)
to obtain \(M^{68}\le\kappa^{138}2^{70}r^{350}\gamma^{140}V^{70}\).
Multiply by \(r^{70j}\), where \(j=v_r(q+1)\). Since
\(\gamma r^j<2m\) and \(M>r^{a-j+1}\), this gives
\[
 r^{68a+2j-282}\le\kappa^{138}4^{70}Z^{70}.
\]
For \(a\ge8\) the exponent on the left is at least \(24a\).
Thus \(r^a\le (L\kappa)^{300} Z^3\), and \(q<2r^a\) suffices.
When \(a\le6\) and \(r\le2m\) we have \(q<4r^{a-1}\).
If \(a=6\), use the same argument with \(24(a-1)=120\).
If \(a\le4\), use \(r\le2Z\).

It remains to consider \(a=2,4,6\) and \(r>2m\).
In particular \(j=0\), since \(j>0\) would give \(r\le\gamma r^j<2m\).
We have \(K=a,\ \gamma=m,\ Z=m^2V\).

\subsection{Returning prime powers and an integral gap}
Call a row \(t^b\Vert B\) returning if \(S_b(t)=r^ku\) with
\(k>0,\ r\nmid u\). Let \(B_0\) be the product of the other prime
powers and \(d=\sigma(B_0)\). We mark sums and products over
returning rows by a prime. By \eqref{eq:budget},
\(\sum' k=a\) and \(V=d\prod' u\).
For each such row, \(b\ge2\) is even and \(r^ku/2<t^b<r^ku\).
Writing \(e_t=v_t(V)\), we have \(t^{e_t}u\mid V\) since \(t\nmid u\).
Whenever \(e_t<b\), we have \(t^{b-e_t}\mid G\) and hence
\begin{equation}\label{eq:sharp-rows}
 t\le(a+1+m)^k u^a,\qquad t^b\le t^{e_t}(a+1+m)^k(tu)^a
\end{equation}
by the two congruences in Section~\ref{sec:precisions}.

Write \(I(n)=\sigma(n)/n\). The identity
\begin{equation}\label{eq:gapone}
 2B_0=d\, I(q) I(r^a)\prod\nolimits' I(t^b)
\end{equation}
gives \(1\le2B_0-d\le d((1+2/\ell)^{a+2}-1)\), with
\(\ell\) the least of \(q,r\) and the returning primes.
Each factor after \(d\) is greater than one and at most \(1+2/\ell\).
The binomial expansion gives \(\ell\le(3^{a+2}-1)d\).
In particular \(\ell\le L^2d\), and \(\ell\le Ld\) if \(a\le4\).

\subsection{The quadratic supplier}
For \(a=2\) it suffices to prove \(r^2\le L^{60}mZ^3\), since
\(qm=S_2(r)<2r^2\). Suppose \(r>LZ\), the other case being immediate.
Then \(\ell=t\le Ld\) for some returning prime \(t\), and every returning
row has \(t^b>r/2>V\). By \eqref{eq:sharp-rows},
\begin{equation}\label{eq:two-aux}
 r^k\le L Zt^2,\qquad k=1\ \Longrightarrow\ r\le8mt^{e_t+2}u .
\end{equation}
For \(k=2\), the first inequality gives \(r^2\le L^3 Z^3\).
Otherwise write \(S_b(t)=ru,\ S_{b'}(s)=rw\), where \(s>t\).
Thus \(V=duw\). Put \(e=e_t,\ f=e_s\).

If \(b=2\), use \(t\le4mu^2\) and \(t\le Ld\) to get
\(ru<2t^2\le8L mdu^2\). If \(t^4\le7Z\), the first inequality
in \eqref{eq:two-aux} suffices. Suppose \(b\ge4,\ e\ge3\).
For \(b=4\), \(r^3<8t^{12}\le8V^4\) suffices.
For \(b\ge6\) and \(e=3\), we have \(t^2\mid G\), so
\(t\le7mu\) by \eqref{eq:lift1}, giving \(t^4\le7mV\).
For \(e\ge4\) we already have \(t^4\le V\).

We may now assume \(b\ge4,\ e\le2\). Thus \(t^2\mid G\),
\(t\le7mu\) and \(mt^2w\le7LZ\).
If \(f\le1\), we claim \(r\le L^2m^4w^3\).
For \(b'=2\), \(s\le4mw^2\) and \(rw<2s^2\) give the claim.
For \(b'=4\), use \(s\le7mw\) since \(s^2\mid G\).
For \(b'\ge6\), we have \(s^6<rw\le8ms^3w^2\) by \eqref{eq:two-aux},
so \(r\le64m^2w^3\). It follows in all three cases that
\(rt^6\le L^8 m Z^3\). Multiply by \(r^3\le L^3 Z^3 t^6\)
to get \(r^4\le L^{11}m Z^6\), as desired.

Finally let \(f\ge2\). If \(e+f\ge4\), then \(t^4\le t^es^f\le V\).
For \(e=0\) we have \(r\le8mt^2u\le8LZt\).
In the remaining case \(e=1,\ f=2\), we have \(b'\ge4\)
since \(s^{b'}>V\). Thus \(s^2\mid G\), and \(s\le7mw\) gives
\(r\le8mt^3u\le56LZt^2/s\le56LZt\).
In the last two cases use \(t^2\le7LZ\). This settles \(a=2\).

\subsection{Higher return weights in the radical}
Let \(a\) be 4 or 6 and set
\[
 T=\sum\nolimits' c(b)k,\qquad
 c(2)=0,\quad c(4)=c(6)=6,\quad c(b)=9\quad(b\ge8).
\]
For each returning row, \(24+b c(b)\le12b\). Consequently
\(t^{24}r^{c(b)k}\le 2^{9k}(t^b)^{12}\).
The same inequality holds for the other rows with \(k=0\), so
\[
 R_B^{24}r^T\le2^{54}B^{12},\qquad
 \rho^{24}r^T\le2^{90}r^{72+12a} Z^{12}
\]
by \(B=GV/2\le2r^aV\) and \eqref{eq:radical}.
Applying \eqref{hyp} to \(X+C=M\) now gives
\[
 r^{1656(a+1)+70T}\le
 \kappa^{1656}2^{6300}r^{70(72+12a)}Z^{840}.
\]
For \(a=4,\ T\ge18\) or \(a=6,\ T\ge6\), the difference of
the two exponents of \(r\) is at least \(280a\).
This gives \(r^a\le L^{10}\kappa^6Z^3\).

It remains to treat smaller \(T\). Assume for a contradiction that
\begin{equation}\label{eq:thin}
 r^a>L^{300}Z^3.
\end{equation}
In particular \(r>10^5\) and \(L^3Z<r^2\).
For two rows \(S_2(x)=r^ku,\ S_2(y)=r^kw\) of equal weight,
\(x<y\), the spacing \eqref{eq:spacing} gives
\begin{equation}\label{eq:repeat}
 r^k\le2y,\qquad r^k<4w .
\end{equation}
Thus weight \(k\ge2\) cannot repeat among squares. Weight one occurs
at most twice, since three rows would give \(V>r^2/16\).

\subsection{The sextic supplier}
Here \(T<6\), so every return is a square. A row \(S_2(t)=r^ku\)
with \(k\ge4\) would have \(t>1.2r^2\).
Indeed if \(k=4\) then \(u\ge3\), by parity and
\(t^2<S_2(t)<(t+1)^2\). If \(k\ge5\), use \(2t^2>r^5\).
In particular \(t>V\) and \(t^2\mid G\).
Reduce \(uG\) modulo \(t^2\). The positive integer
\begin{equation}\label{eq:positive}
 (1+t)S_{a-k}(r)+u(S_{k-1}(r)+m)
\end{equation}
is divisible by \(t^2\).
Its first term is at most \(1.03t r^2\), since \(r,t>10^5\).
The second is at most \(3u r^{k-1}<6t^2/r\).
Their sum is less than \(t^2\), a contradiction.

Since \(\sum' k=6\), the bounds on repetition force one row
of weight two and one of weight three. Write them as
\[
 S_2(y)=r^2v,\qquad S_2(z)=r^3w .
\]
As \(y^2<r^2V\), we have \(2y<r^2\), so \(z>y\) by
\eqref{eq:spacing}. The prime \(r>3\) cannot divide both
\(z-y\) and \(z+y+1\), by the proof of that spacing inequality.
Thus \(z=y+ir^2\) or \(z=ir^2-y-1\), with \(i\ge1\) and \(ir^2\le2z\).
In particular \(i^2 r<4w\). Expanding \(S_2(z)\) modulo \(r^3\)
and cancelling \(r^2\) gives \(r\mid v\pm i(2y+1)\), whence
\[
 r\mid v^2+3i^2
\]
by \((2y+1)^2=4r^2v-3\).
Since \(3i^2<12w/r<r/2\), it follows that \(r\le2v^2\).

The first integral gap gives \(r\le L^5d^2\), since
\(q>r\) and every returning prime satisfies \(2t^2>r\).
Combining the last bounds with \(r<4w\), we obtain
\(r^4\le L^6(dvw)^2\le L^6 Z^2\), contrary to \eqref{eq:thin}.

\subsection{Two quotients at a returning square}
Let \(a=4\), \(T<18\). We show that every returning square
has weight one. For \(S_2(t)=r^ku\) with \(k\ge3\),
\(2t^2>r^3>4V^2\) by \eqref{eq:thin}. Hence \(t^2\mid G\).
Apply \eqref{eq:positive}, whose first term is now at most
\(1.03tr\). The sum is again positive and less than \(t^2\).

Suppose \(S_2(y)=r^2v\). Then \(v\ge3\) by the same parity and
consecutive-squares argument, so \(y>r\). Since \(y^2>V\) we have
\(y\mid G\). If \(y\mid V\), then \(yv\mid V\) and
\(y\le36m^2 v^4\) by \eqref{eq:sharp-rows}. Hence
\[
 Z^8\ge m^{16}(yv)^8>m^{16}r^8v^{12}/16
       \ge r^{11}/(16\cdot36^3),
\]
contrary to \eqref{eq:thin}. Therefore \(y^2\mid G\).

We use two successive quotients, as in
Sussman \cite[lines 1231--1252]{SussmanCode}, and reduce them
in the opposite direction, modulo \(v\).
Indeed, substituting \(r^2v=1+y+y^2\) into \(v^2G\)
modulo \(y^2\) gives positive integers \(l,h_0\) with
\[
 ly=1+v+(1+m)v^2+v(1+v)r,\qquad
 h_0 y=vr+a_0,\qquad a_0=l+2+v .
\]
Modulo \(v\) these imply \(ly\equiv1,\ h_0 y^2\equiv1+2y\).
As \(y^2+y+1\equiv0\), we have \(y^3\equiv1\), so
\(h_0\equiv y+2y^2\equiv-y-2\). In particular
\[
 v\mid h_0^2+3h_0+3 .
\]
Set \(s_0=h_0^2-v\). Squaring \(h_0y>vr\) shows \(s_0>0\).
The congruence now gives
\[
 v\le s_0+3h_0+3\le s_0+(v+s_0)/4+12,\qquad v\le18s_0 .
\]
For the middle inequality use \((h_0-6)^2\ge0\).

We have \(v\le y<rv\) by \(2v<r^2\) and
\(y^2<r^2v<2y^2\). Since \(ly\le6rv^2\),
we obtain \(a_0y\le9rv^2\) and \(a_0\le9rv\).
Consequently
\[
 s_0y^3=\big(v(y+1)+(2vr+a_0)a_0\big)y\le101r^2v^3 .
\]
Squaring and using \(2y^2>r^2v\) gives
\(r^2s_0^2\le8\cdot101^2v^3\), hence \(r^2\le L^3v\).
This contradicts \(L^3Z<r^2\) and excludes weight two.

\subsection{Two equal weights and a resultant}
There are exactly two returning squares. Indeed with at most one
the remaining weight would be at least three, giving \(T\ge18\).
By \eqref{eq:repeat} there are at most two.
Moreover at most one returning row has \(b\ge8\).

The least returning prime may occur to high multiplicity, in which
case the first integral gap alone gives too little information.
Removing its factor from the product gives a second gap. We claim
\begin{equation}\label{eq:gap-two}
 r\le L^{20}d^{12}.
\end{equation}
The first gap gives \(\ell\le L^2d\). If \(\ell=r\) the result
follows. If \(\ell\) is a returning prime of exponent at most six
in \(B\), use \(r<2\ell^6\). Otherwise put \(z=\ell\), write \(b\ge8\)
for its exponent and let \(s\) be the least of the remaining primes
in the product on the right of \eqref{eq:gapone}, including \(q,r\).
Remove the factor \(I(z^b)\) from that product, calling what remains
after \(d\) the product \(P\). Then \(s\le r\), \(r\le2s^6\) and
\(1+1/s\le P\le 1+L/s\), by the same binomial estimate.
The truncation term in \((z-1)I(z^b)=z(1-z^{-b-1})\)
gives an integer
\[
 E=2B_0(z-1)-dz=dz\big((1-z^{-b-1})P-1\big).
\]
We have \(E>0\) because \(z^{b+1}>3r/2>s+1\).
Thus \(1\le E\le Ldz/s\), so \(s\le Ldz\le L^3d^2\),
giving \eqref{eq:gap-two}.

Now let \(S_2(x)=ru,\ S_2(y)=rw\) with \(x<y\).
As \(r\le2y,\ r\le4w\), we cannot have \(y\mid V\), which
would give \(yw\le V\) and \(r^2\le8V\).
In particular \(y\mid G\). As in the sextic case, we have
\(y=ir+x\) or \(y=ir-x-1\), with \(i\ge1,\ ir\le2y\)
and \(i^2 r\le4w\).
Put \(\lambda=r^{-1}\bmod y\). In both cases
\(ru\equiv i^2r^2-ir+1\bmod y\), so \(\lambda\) is a common
root modulo \(y\) of
\[
 Q(T)=T^2-(u+i)T+i^2,\qquad P(T)=1+T+T^2+T^3+(1+m)T^4 .
\]
The second equation follows by dividing \(G\) by \(r^4\) modulo \(y\).

The integer \(R=\operatorname{Res}(Q,P)\) is divisible by \(y\).
We give an elementary bound that also proves \(R\ne0\).
Write \(D_0=u+i,\ E_0=i^2\) and reduce \(P\) modulo \(Q\)
to \(s_1T+t_1\), where
\[
 \begin{aligned}
 s_1&=1+D_0+D_0^2-E_0+(1+m)(D_0^3-2D_0 E_0),\\
 t_1&=1-E_0-D_0E_0+(1+m)(E_0^2-D_0^2E_0).
 \end{aligned}
\]
Then \(R=E_0s_1^2+D_0s_1 t_1+t_1^2\). Substitution of
\(s_1\lambda=-t_1\) in \(s_1^2Q(\lambda)\) proves divisibility
even if \(y\mid s_1\).
To check the signs expand \(R=R_0+mR_1+m^2i^8\), obtaining
\[
 \begin{aligned}
 R_0={}&i^8+i^7+i^6u+i^5(2u-1)+i^4(u^2+u-1)+i^3(3u+1)(u-1)\\
       &+i^2(u^3+3u^2+u)+i(4u^3+3u^2+2u+1)+S_4(u),\\
 R_1={}&2i^8+i^3\big((i^4-1)+(3u-1)(u-1)\big)+i^6(u-1)\\
       &+2i^5(u-1)+i^4(u^2-1)+i^2(u^3+2u^2)+4iu^3+u^4 .
 \end{aligned}
\]
Every group is nonnegative and \(R_0>0\).
The sum of the positive coefficients after full expansion is 49.
Thus \(y\le R\le49m^2u^4i^8\). Combining this with \(i^2r\le4w\)
and \(duw\le V\), we have
\[
 r^5 d^4\le98\cdot4^4 m^2(duw)^4\le L^2Z^4 .
\]
Cube this estimate and multiply by \eqref{eq:gap-two} to get
\(r^{16}\le L^{26}Z^{12}\), contradicting \eqref{eq:thin}.
This proves \eqref{eq:qZ} and completes the proof of Theorem~\ref{thm:10}.

\subsection{Fixed ratios from the rational multiplier}\label{sec:tail}

There is a quantitative overlap with the spectral result even when
\(N/q\) has many primes of multiplicity one. We give the details since
\cite[Theorem 3.3]{Sussman} assumes a square residual.

\begin{prop}\label{prop:tail}
Assume \(\abcj{69}(\kappa)\). Without a spectral input,
\eqref{eq:B1}--\eqref{eq:B3} hold in their respective domains
for \(q\ge\kappa^3\), and \eqref{eq:B4} holds for \(N\ge\kappa^9\).
In the full range, with \(H_*=\Mexp h_*\),
\[
 q^{3H_*+1}<\max(A,\kappa^3)(150A^2N)^{H_*}.
\]
\end{prop}

\begin{proof}
Suppose \eqref{eq:B1} fails with \(q\nmid D\).
Section~\ref{sec:reduce} up to \eqref{eq:scaleN} gives
\(S^H<q<X\) and \(q^3<3AN\).
Thus \(F>700\) by the short range argument following
\eqref{eq:short}. By \eqref{eq:linear}, \(B_1^{1000}<X^2\).
We have \(\rad(B)^2\le BB_1\) and
\(MV=(r-1)AB\). As in \eqref{eq:radical},
\[
 \rho^2\le\big(Ar(r-1)C\rad(B)\big)^2
 \le r^5 A\gamma^2 V B_1 M \le r^5 S^4 B_1 M .
\]
Now \(r^{1400}\le X^2,\ S^{1120}\le X,\ B_1^{280}\le X\).
Together these imply \((r^5 S^4 B_1)^{70}\le X<M\).
Squaring \eqref{hyp} for \(X+C=M\) gives
\(M^{138}\le\kappa^{138}M^{71}\), hence
\(q<X<M\le\kappa^{138/67}\le\kappa^3\).

Thus \eqref{eq:B1} holds for \(q\ge\kappa^3\).
The deductions of \eqref{eq:B2}--\eqref{eq:B4} in
Section~\ref{sec:reduce} use no further comparison.
For the last assertion, \(q\mid D\) or the validity of
\eqref{eq:B1} gives \eqref{eq:B3} directly. In the failure case use
\(q<\kappa^3\) and \(q^3<3AN\).
\end{proof}

\appendix
\section{Applying the strict spectral comparison directly}\label{sec:direct}

Here we recover Proposition~\ref{prop:comparison} from the interface
\code{OAI.NumberTheory.Beal.Spectral.inequality}
at the revision specified in \cite{SpectralLean}. This calculation explains
the formal proof route and its extra stability requirement.
The free-weight corollary and this comparison share the external spectral
theory. We use the notation of Section~\ref{sec:spectral}.

\subsection*{The input and normalization}
The comparison takes a totally complex Galois number field such as
\(E=\Q(\eta)\), a nonzero integral row \(x\), determinant-one local
bases with \(w_v,c_v\ge0,\ d_v\le c_v\), a band, and a padded matrix
of integral rows. Only finitely many triples \((w_v,c_v,d_v)\)
may be nonzero.
For a basis \((\alpha,\beta)\), the pivot and cross of a row \(Z\) are
\[
 \operatorname{pivot}(Z)=Z_0\beta_1-Z_1\beta_0,\qquad
 \operatorname{cross}(Z)=\alpha_0Z_1-\alpha_1Z_0 .
\]
The pivot of \(x\) must be nonzero. The local slope is
\(\operatorname{cross}(x)/\operatorname{pivot}(x)\).
Take
\[
 x=(a,b)=(Cz,C\eta),\qquad a^2-Ca+CM/4=0,\qquad b^2=-CX .
\]
Thus \(x\) is integral as \(4\mid M\). Its slopes are those in the
table of Section~\ref{sec:spectral}, whose denominators are nonzero.
Only places over primes dividing \(rMC\) can have nonzero data.
The local absolute value has \(|p|_v=p^{-1}\). The local conditions
in the code use prime units, so the parameters passed to
\code{JBound} are \(c_v/\log p,d_v/\log p\).

\subsection*{Uniformity over approximate derivations}
The code asks for the first-order estimate for every map \(J\) on
the algebraic closure of \(\Q_p\) into \(\mathbb C_p\) satisfying
\begin{align*}
 |J(u+v)-J(u)-J(v)|&\le\max(|u|,|v|),\\
 |J(uv)-uJ(v)-vJ(u)|&\le|u|\,|v|.
\end{align*}
We verify these estimates for the same local choices.
The rules give \(J(0)=0\), \(|J(1)|\le1\), and integrality of \(J\)
on rational integers by addition and negation. Inverting units gives
the assertion on \(p\)-integral rationals. Induction on \(m\ge1\)
then gives \(\nu J(p^m u)\ge(m-1)\log p\) for rational units \(u\).
For odd \(p\) and \(y^2\) rational, \(\nu(y)=c\ge0\), the error
\(J(y^2)-2yJ(y)\) has valuation at least \(2c\).
It follows that \(J(y)\) is integral if \(c=0\), and has valuation
at least \(c-\log p\) if \(c>0\).
For \(c>0\), addition and inversion give
\(\nu J((1+y)^{-1})\ge\min(0,c-\log p)\).
The product rule with its permitted error proves \eqref{eq:ram}
with \(J\) in place of \(\partial\). This covers \(p=r\)
and \(p\mid C\), with \(y=\eta,1/\eta\), respectively.

At an active prime the two factors \(\eta-1,\eta+1\)
have integral \(J\)-values. Write \(u\) for the unit and \(v\)
for the factor of valuation \(m_p\log p\). Since \(uv=-M/C\)
is rational, the rational estimate gives
\(\nu J(uv)\ge(m_p-1)\log p\).
The product error and \(vJ(u)\) have valuation at least \(m_p\log p\).
It follows that \(\nu J(v)\ge(m_p-1)\log p\), and multiplying
by the appropriate unit factor gives the same bound on the slope.
At the remaining odd primes \(\eta\) is a unit and its \(J\)-value
is integral, as are those of \(z\) and \(-z/\eta\).
At 2 use \(z^2-z=-M/(4C)\) directly. The errors give integrality
of \(J(z^2-z)-(2z-1)J(z)\), so \(J(z)\) is integral since
\(2z-1\) is a unit. This yields integrality of \(J(\eta)\)
and of \(J(-z/\eta)\) without division by 2.

\subsection*{Strict stability for every line}
On the band \([1,2)\) the reciprocal width is \(1/2\)
and the logarithmic length is \(\log2\). Let
\[
 W=\sum_v n_v w_v,\qquad
 L(Z)=\sum_{\operatorname{cross}_v(Z)=0}n_vw_v .
\]
The stability condition is \(W/2-L(Z)\ge\rho\) for some
\(\rho>1/2\) common to every \(0\ne Z\in E^2\).
With the trial weights above, \eqref{eq:reserve} gives
\[
 W=.341Y+.66025\log\HH+.465\log\LL
 >(.341+.465\cdot.996)Y>.804Y.
\]
If \(Z_1=0\), only the target at \(r\) can contribute to \(L(Z)\),
so \(L(Z)\le.341Y\).
Otherwise set \(u=b-a\) if \(Z_0=Z_1\), and \(u=-a\) if \(Z_0\ne Z_1\).
For every positively weighted place with
\(\operatorname{cross}_v(Z)=0\), the target must be
\((1,1)\) or \((0,1)\), respectively.
Thus \(\operatorname{cross}_v(x)=u\) and
\(|\operatorname{pivot}_v(x)|_v\le1\), giving
\(w_v\le.68c_v\le-.68\log|u|_v\).
The nonzero algebraic integer \(u\) has squared modulus \(CM/4\)
at both complex embeddings. At every other finite place
\(-\log|u|_v\ge0\). The product formula and \eqref{eq:smallC} give
\[
 L(Z)\le .34\log(CM/4)\le .34(\log C+Y)\le(153/400)Y .
\]
Since \(Y>350\), both cases give \(W/2-L(Z)>1\).
We may take \(\rho=1\). This proof does not need an explicit
pairing of the two places over each split prime.

\subsection*{The padded matrix and the bound}
Use the rows \(x,\bar x,(1,1)\), followed by
\((3CX-C^2)/2\) copies of \((1,0)\), and finally two zero rows.
The copy count is a nonnegative integer by \eqref{eq:smallC}
and oddness of \(C,X\).
The first two rows provide the Galois slots.
For either embedding let \(T\) be the matrix of these rows.
The contribution of \(x,\bar x\) to \(T^*T\) is
\[
 \begin{pmatrix}(C^2+CX)/2&CX\\ CX&2CX\end{pmatrix}.
\]
It follows that
\[
 \Xi=I+T^*T=(CX+1)\begin{pmatrix}2&1\\1&2\end{pmatrix}.
\]
In the notation of \cite{SpectralLean}, \(j_*\) is the average
of \(\tfrac12\log|\det\Xi|\) and \(S_v\) the average of
\(\tfrac14\log|\det\Xi|+\tfrac12\log|\alpha_v\Xi^{-1}\alpha_v^{\mathsf T}|\)
over embeddings. Hence \(j_*=\log(\sqrt3(CX+1))\), and
\(S_v=S_0\) for every positively weighted target.
Put \(\delta_v=-\log\max(|a|_v,|b|_v)\).
The local valuations above give \(2\sum_v n_v\delta_v=\log C\).

The stated spectral inequality with this band reads
\[
 \sum_v n_v(\psi_v+\delta_v-w_vS_v)
 \le\tfrac12(j_*+2\log2+4\theta_*),\qquad
 2\theta_*=2\log2-\gamma_{\rm E}-\log(2\pi)<0 ,
\]
where \(\psi_v\) is precisely \eqref{eq:integral}.
The measure in the code is the pushforward of real Lebesgue measure
by the exponential map. Doubling and moving the \(\delta_v\) terms
gives
\[
 \sum_v n_v\,2(\psi_v-w_vS_v)
 \le j_*-\log C+2\log2\le Y+\log(8\sqrt3)<Y+\log50 .
\]
The lower bounds in Section~\ref{sec:spectral}, including the loss
at \(C\), give \eqref{eq:comparison} as claimed.

\section{Scope of the Lean verification}\label{formal}

The following table lists what has been checked in Lean~4.34.1.
The arithmetic files use the divisor-sum library adapted from
Taylor \cite{TaylorFactors}. The accompanying source archive gives
the exact declarations, pinned dependencies and replay instructions.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}>{\raggedright\arraybackslash}p{.71\linewidth}@{}}
\toprule
Result & Checked statement and remaining input\\
\midrule
Theorem~\ref{thm:general} and Corollary~\ref{thm:600}
 & \code{unconditional\_reductions} and \code{paired\_reductions}
   retain a possible failure of spectral comparison.
   The written proof excludes it.\\[4pt]
Theorem~\ref{thm:extra}
 & \code{finite\_interpolation} proves the finite interpolation step.
   Section~\ref{sec:interpolate} supplies the asymptotic argument.\\[4pt]
Theorem~\ref{thm:supply}
 & \code{DivisorBound.elementary\_suite} includes the cube-free case.\\[4pt]
Theorem~\ref{thm:mass}
 & \code{MassAudit.strong\_suite} gives the integer-power statements
   for every \(d\).\\[4pt]
Theorem~\ref{thm:10} and Proposition~\ref{prop:tail}
 & \code{DivisorBound.canonical\_10} and \code{DivisorBound.tail\_suite}
   assume \(\abcj{69}(\kappa)\). The transfer
   \code{from\_effective\_suite} takes \code{EffectiveBound} as input.\\
\bottomrule
\end{tabular}
\end{center}

The spectral application still requires the passage to actual places,
Haar integration and the global comparison. In the rational branch
the upstream effective theorem remains an input to the checked
implications. Neither complete application has been replayed end to end
in this build. The Lean~4.36.0 verification reported in \cite{V1,Port}
concerns the earlier exponent \(9/28\).

\paragraph{Contributions.}
Haozun Huang selected the problem and research direction.
OpenAI Codex developed the arguments, compared them with the work
of Yates and Sussman, and prepared the manuscript, Lean sources and
verification scripts. The text is primarily AI-generated.
Human review of the new proofs is pending.

\end{document}